\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{newtxtext}
\usepackage[textwidth=150mm,top=26mm,bottom=28mm,headheight=15pt]{geometry}
\usepackage{fancyhdr}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxmath}
\usepackage{booktabs}
\usepackage{array}
\usepackage{graphicx}
\usepackage{caption}
\usepackage{flafter}
\usepackage[section]{placeins}
\usepackage{xcolor}
\definecolor{navy}{HTML}{174A82}
\definecolor{pine}{HTML}{006051}
\definecolor{plum}{HTML}{633B85}
\definecolor{wine}{HTML}{78283A}
\usepackage{hyperref}
\usepackage{microtype}
\usepackage{enumitem}

\hypersetup{
  colorlinks=true,
  linkcolor=navy,
  citecolor=pine,
  urlcolor=wine,
  pdftitle={Certified Nonlinear KAM Stability of Planar Three-Body Periodic Orbits and a Satellite Choreography},
  pdfauthor={Samuil Petkov}
}

\newtheorem{theorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\D}{\mathbb{D}}
\newcommand{\Tsi}{T_{\mathrm{SI}}}
\newcommand{\taun}{\tau_{\mathrm{norm}}}
\newcommand{\rmin}{r_{\min}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Fix}{\operatorname{Fix}}

\title{\bfseries\Large Certified Nonlinear KAM Stability of Planar Three-Body Periodic Orbits and a Satellite Choreography}
\author{Samuil Petkov\\[2pt]
\small Department of Physics, \'Ecole normale sup\'erieure, Universit\'e PSL, Paris, France}
\date{\small 21 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Three equal masses moving under Newtonian gravity can trace the same closed curve a third of a period apart. We study the stability of six periodic motions in the plane at zero angular momentum. One of them is a satellite of the Figure-Eight. We verify that its three bodies follow a single curve in the inertial frame and that its period, after rescaling for energy, differs from that of every repeated Figure-Eight.

For each orbit we enclose the return map through third order and check how the frequencies of nearby oscillations change with their amplitudes. The Kolmogorov--Arnold--Moser theorem then gives families of invariant tori around the periodic orbit in the reduced system. Their relative measure tends to one as the neighborhood shrinks. This conclusion allows exceptional trajectories and does not imply that every nearby trajectory stays close for all time.
\end{abstract}

{\small\noindent\textit{2020 Mathematics Subject Classification.} Primary 70F07, 37J40. Secondary 65G20, 70H08, 68V20.\par
\noindent\textit{Keywords.} Planar three-body problem, choreographies, KAM stability, Birkhoff normal form, computer-assisted proofs, validated integration, Lean 4.\par}

\section{Introduction}
\label{sec:intro}

In a \emph{choreography}, the three bodies follow the same closed path, each arriving one third of a period after the preceding one. The Figure-Eight is the best-known example for three equal masses moving in a plane. Moore~\cite{Moore1993} found it numerically, and Chenciner and Montgomery~\cite{ChencinerMontgomery2000} proved its existence by a variational argument. Sim\'o~\cite{Simo2001,Simo2002} studied further choreographies and their stability.

To test stability, record the positions and velocities whenever the bodies pass through a chosen configuration, for example when they become collinear with a specified orientation of crossing. The rule that takes one record to the next is a \emph{return map}. We choose a return for which the periodic orbit gives a fixed point. Its linearization describes infinitesimal oscillations. For nonlinear stability one also needs to know how the frequencies change as the oscillations grow.

Kapela and Sim\'o~\cite{KapelaSimo2007,KapelaSimo2017} established nonlinear Kolmogorov--Arnold--Moser (KAM) stability for the Figure-Eight. Their computer-assisted proof encloses the derivatives of the return map through order three. These derivatives, together with the value of the map, form its \emph{third-order jet}. From this jet one can test for low-order resonances and calculate the leading change of frequency with amplitude, known as the twist.

Beyond the Figure-Eight, numerical continuation and variational searches uncovered hundreds of collisionless periodic solutions in the planar equal-mass zero-angular-momentum problem, beginning with the Broucke--Hadjidemetriou--H\'enon family~\cite{BrouckeBoggs1975} and expanding through the topological classifications of \v{S}uvakov and Dmitra\v{s}inovi\'c~\cite{SuvakovDmitrasinovic2013} and the Figure-Eight satellite search of \v{S}uvakov~\cite{Suvakov2014}. Most recently, Hristov, Hristova, and Tanikawa~\cite{Hristov2026} mapped the collinear Eulerian initial-velocity plane $(v_x, v_y)$ to 100-digit accuracy, identifying 971 linearly stable periodic candidates organized into four distinct stability regions: Figure-Eight/Satellites, Moth, Broucke, and Schubart/Butterfly.

A difficulty with carrying out this calculation on other orbits is that two bodies can pass very close to one another. The gravitational force then changes rapidly. A time step adequate for most of the orbit can be too long to control even the distance between the bodies during the encounter. We subdivide the trajectory and bound the solution and its derivatives on each segment, including the times between the two endpoints.

\paragraph{The six orbits.}
All the trajectories considered here were found previously~\cite{Moore1993,SuvakovDmitrasinovic2013,Suvakov2014,Hristov2026}. The Figure-Eight provides a comparison with an established proof. Earlier work also treats Moth~II and Butterfly~III~\cite{GoCheckYourself2026}. We include Moth~I, a Broucke orbit and the $k=7$ satellite found by \v{S}uvakov. Together these examples cover the four regions of the initial-velocity plane described above.

The satellite raises a separate question. After removing overall rotation, a configuration that returns to the same shape may still have turned through a nonzero angle in the laboratory~\cite{MontgomeryPhase}. We therefore reconstruct the motion in the inertial frame before identifying the satellite as a choreography. Comparing periods at a common energy then distinguishes it from a repeated Figure-Eight.

\paragraph{The stability criterion.}
Fix unit masses $m_1 = m_2 = m_3 = 1$, gravitational constant $G = 1$, zero total linear momentum, and zero angular momentum $L = 0$. Quotienting by translations and planar rotations reduces the twelve-dimensional phase space to a three-degree-of-freedom (3-DOF) Hamiltonian system on a six-dimensional shape phase space (Section~\ref{sec:symplectic}). Fixing a negative energy level $H = E_0 < 0$ and restricting to a transverse collinear syzygy section $\Sigma = \{q_3 = 0,\, \dot{q}_3 > 0\}$ yields a real-analytic exact symplectic Poincar\'e return map $P \colon U \subset \Sigma \to \Sigma$ in four canonical variables. By the Moser twist theorem~\cite{Moser1962}, Arnol'd's persistence theorem~\cite{Arnold1963}, Moser's Hamiltonian normal-form analysis~\cite{Moser1968}, and the explicit finite-jet KAM formulation of Kapela and Sim\'o~\cite[Section~5]{KapelaSimo2017} (see also Meyer, Hall, and Offin~\cite{MeyerHallOffin2009}), suppose $z^* \in \Sigma$ is a fixed point of $P$ satisfying three conditions:
\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=1pt,topsep=3pt]
  \item \emph{Strict ellipticity:} $DP(z^*)$ has two distinct conjugate pairs of eigenvalues $\lambda_j, \bar{\lambda}_j \in S^1 \setminus \{\pm 1\}$, equivalently Floquet traces $\mu_j = \lambda_j + \lambda_j^{-1}$ with $-2 < \mu_1 < \mu_2 < 2$;
  \item \emph{Order-4 nonresonance:} $\lambda_1^{k_1} \lambda_2^{k_2} \ne 1$ for all 40 signed integer pairs $(k_1, k_2) \in \Z^2$ with $0 < |k_1| + |k_2| \le 4$;
  \item \emph{Birkhoff twist non-degeneracy:} the symmetric $2 \times 2$ normalized fourth-order Birkhoff normal-form twist matrix $\taun$ has $\det(\taun) \ne 0$.
\end{enumerate}
Then within every sufficiently small ball $B_\rho(z^*) \subset \Sigma$, there exists a positive-measure Cantor family of real-analytic $P$-invariant two-dimensional Lagrangian KAM tori (corresponding to invariant 3-tori of the reduced 3-DOF flow on $H = E_0$) whose relative Lebesgue measure in $B_\rho(z^*)$ approaches $1$ as $\rho \to 0$. Because invariant 2-tori have codimension~2 in the four-dimensional section (and 3-tori have codimension~2 in the five-dimensional energy shell), they do not topologically disconnect phase space. Accordingly, our proofs establish \emph{nonlinear KAM stability} in the planar $L=0$ reduced system and explicitly do not assert topological Lyapunov stability, exclusion of exponentially slow Arnol'd diffusion, spatial (3D) stability, or stability for $L \ne 0$.

\section{Symplectic Reduction and Inertial Choreography Reconstruction}
\label{sec:symplectic}

\subsection{Zero-angular-momentum reduction and the collinear syzygy section}
\label{subsec:reduction}

Let $r_1, r_2, r_3 \in \R^2$ denote the planar positions of three equal unit masses with center of mass fixed at the origin ($r_1 + r_2 + r_3 = 0$, $v_1 + v_2 + v_3 = 0$). Introducing relative positions $u = r_1 - r_3$ and $v = r_2 - r_3$, the center-of-mass kinetic energy is $K = \frac{1}{3}(|\dot{u}|^2 + |\dot{v}|^2 - \dot{u}\cdot\dot{v})$. Under the Legendre transformation $P_u = (2\dot{u} - \dot{v})/3$ and $P_v = (2\dot{v} - \dot{u})/3$ (with inverse $\dot{u} = 2 P_u + P_v$, $\dot{v} = P_u + 2 P_v$), this transforms identically into $K = |P_u|^2 + |P_v|^2 + P_u \cdot P_v$.

Whenever $r_1 \ne r_3$, we pass to the rotating orthonormal frame $(e_1, e_2)$ aligned with $u = q_1 e_1$ ($q_1 = |u| > 0$, $e_2 = e_1^\perp$) and decompose $v = q_2 e_1 + q_3 e_2$, $P_u = p_1 e_1 + d e_2$, and $P_v = p_2 e_1 + p_3 e_2$. The total angular momentum is $L = u \times P_u + v \times P_v = q_1 d + q_2 p_3 - q_3 p_2$. Imposing $L = 0$ solves uniquely for the transverse momentum component $d = (q_3 p_2 - q_2 p_3)/q_1$, yielding the 3-DOF reduced Hamiltonian
\begin{equation}
  H(q_1, q_2, q_3, p_1, p_2, p_3)
  = p_1^2 + p_2^2 + p_3^2 + p_1 p_2 + d^2 + d p_3
    - \frac{1}{q_1} - \frac{1}{\sqrt{q_2^2 + q_3^2}} - \frac{1}{\sqrt{(q_1 - q_2)^2 + q_3^2}}.
  \label{eq:Hred}
\end{equation}
Collinear configurations (syzygies) occur precisely on the hypersurface $\Sigma = \{q_3 = 0\}$. Setting $\ell = q_2/q_1$, the $L=0$ constraint simplifies to $d = -\ell p_3$ on $\Sigma$, and the reduced kinetic energy separates as $K|_{\Sigma} = p_1^2 + p_2^2 + p_1 p_2 + (1 - \ell + \ell^2) p_3^2$. Because the moving frame rotates at angular velocity $\omega = (2 d + p_3)/q_1$, the normal crossing speed across $\Sigma$ obeys
\begin{equation}
  \dot{q}_3\big|_{q_3 = 0} = 2 p_3 + d - q_2 \omega = 2(1 - \ell + \ell^2) p_3,
  \qquad 1 - \ell + \ell^2 = \Bigl(\ell - \tfrac{1}{2}\Bigr)^2 + \tfrac{3}{4} \ge \tfrac{3}{4} > 0.
  \label{eq:transversality}
\end{equation}
Hence $\sgn(\dot{q}_3) = \sgn(p_3)$ everywhere on $\Sigma$ without exception. On a fixed energy surface $H = E_0$, solving $H|_{\Sigma} = E_0$ determines $p_3$ uniquely once the crossing orientation $\sigma = \sgn(p_3) \in \{\pm 1\}$ and middle body $m \in \{1, 2, 3\}$ are specified, so $(q_1, q_2, p_1, p_2)$ furnish global canonical coordinates on each collisionless component of $\Sigma \cap \{H = E_0\}$ with symplectic form $\omega = dq_1 \wedge dp_1 + dq_2 \wedge dp_2$. Each syzygy along an orbit records the middle body label $m \in \{1,2,3\}$; concatenating these labels over one period produces the orbit's syzygy word, whose cyclically stutter-reduced primitive root classifies the orbit's topological braid type~\cite{SuvakovDmitrasinovic2013,Hristov2026}.

\subsection{Reversing involutions and zero-phase inertial reconstruction}
\label{subsec:symmetry}

In the four-dimensional section coordinates $z = (q_1, q_2, p_1, p_2)$, two linear transformations govern the periodic orbits certified here:
\begin{align}
  R_2(q_1, q_2, p_1, p_2) &= (q_1,\; q_1 - q_2,\; -p_1 - p_2,\; p_2), \label{eq:R2} \\
  \Phi_\sigma^{(s)}(q_1, q_2, p_1, p_2) &= \bigl(s(q_1 - q_2),\; s q_1,\; -s p_2,\; s(p_1 + p_2)\bigr), \qquad s = \sgn(q_1 - q_2) \in \{\pm 1\}. \label{eq:PhiSigma}
\end{align}
Direct calculation confirms that $R_2^2 = \mathrm{id}$ is strictly \emph{anti-symplectic} ($R_2^* \omega = -\omega$), so $R_2$ acts as a time-reversing involution ($R_2 P R_2 = P^{-1}$) with fixed locus $\Fix(R_2) = \{q_2 = q_1/2,\; p_2 = -2p_1\}$ corresponding to Eulerian midpoint syzygies. By contrast, $\Phi_\sigma^{(s)}$ is strictly \emph{symplectic} ($(\Phi_\sigma^{(s)})^*\omega = +\omega$) on each constant-sign branch $s^2 = 1$, represents the cyclic body permutation $\sigma(r_1, r_2, r_3) = (r_2, r_3, r_1)$ in reduced coordinates, maps middle-body labels cyclically ($2 \mapsto 1 \mapsto 3 \mapsto 2$), and preserves the syzygy crossing orientation identically via $\tilde{p}_3 = \frac{s(q_1 - q_2)}{q_1} p_3$ (since $q_1 > 0$ and $s(q_1 - q_2) > 0$).

Certifying periodicity or choreographic symmetry in reduced coordinates does not automatically rule out a geometric rotation in the inertial plane: a reduced relation $\pi X(t + T) = \pi X(t)$ and $\pi X(t + \delta) = \pi \sigma X(t)$ with $3\delta \in \{T, 2T\}$ implies only $X(t + T) = B X(t)$ and $X(t + \delta) = A \sigma X(t)$ for some rotations $A, B \in SO(2)$. Even when $B = I$, the identity $A^3 = I$ still permits a $120^\circ$ or $240^\circ$ rotating-frame relative choreography rather than an inertial choreography. To close this gap without computing an extra angular integral, we use the universal inertial reversing involution
\[
  G(r_1, r_2, r_3;\; v_1, v_2, v_3) := (-r_3, -r_2, -r_1;\; v_3, v_2, v_1),
\]
whose spatial factor is the isotropic $180^\circ$ rotation $-I \in SO(2)$ composed with the body swap $\tau_{13}$. Because $-I$ lies in the center of $SO(2)$, $G$ commutes with every planar rotation $A \in SO(2)$, in contrast to a reflection $S \in O(2) \setminus SO(2)$, which satisfies $S A S = A^{-1}$ and fails to constrain $A$.

\begin{theorem}[Inertial Periodicity and Zero-Phase Choreography Reconstruction]
\label{thm:inertial}
Let $X \colon \R \to (\R^2)^3$ be a collisionless center-of-mass solution of the planar equal-mass $L=0$ three-body equations with $r_1(0) \ne 0$.
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=2pt,topsep=3pt]
  \item \emph{Inertial periodicity.} Suppose the $n$-segment reduced trajectory is $R_2$-reversible with even $n$ and intersects $\Fix(R_2)$ with middle body~$2$ at segments $0$ and $n/2$. Then at both syzygies $q_2 = q_1/2$, $p_2 = -2p_1$, $q_3 = 0$, and $L = 0$ imply $r_2 = 0$, $r_1 = -r_3$, $v_1 = v_3$, and $v_2 = -2 v_1$, so $G$ fixes the full phase-space state at $t = 0$ and at the half-period $t = T/2$. By time-reversal equivariance and uniqueness of collisionless solutions to Newton's equations, $G X(t) = X(-t)$ and $G X(T/2 + t) = X(T/2 - t)$ for all $t \in \R$, yielding exact zero-drift inertial periodicity $X(t + T) = X(t)$.
  \item \emph{Zero-phase inertial choreography.} Suppose in addition that $X(t + \delta) = A \sigma X(t)$ for some $A \in SO(2)$ with $3\delta \in \{T, 2T\}$. Then $A = I$ identically, so $X(t + \delta) = \sigma X(t)$ in the inertial frame.
\end{enumerate}
\end{theorem}

\begin{proof}
For (1), evaluating $X(t + T)$ via the second reversal gives $X(t + T) = G X(-t) = G^2 X(t) = X(t)$. For (2), iterating $X(t + \delta) = A \sigma X(t)$ three times and using $\sigma^3 = \mathrm{id}$, $A \sigma = \sigma A$, and $X(t + 3\delta) = X(t)$ yields $A^3 X(0) = X(0)$. Since $r_1(0) \ne 0$ and $SO(2)$ acts faithfully on $\R^2 \setminus \{0\}$, $A^3 = I$. Next, evaluating $X(-\delta) = A^{-1} \sigma^{-1} X(0)$ and applying the reversal identity $X(\delta) = G X(-\delta)$ together with $G A = A G$, $G \sigma^{-1} G = \sigma$, and $G X(0) = X(0)$ gives
\[
  A \sigma X(0) = X(\delta) = G\bigl(A^{-1}\sigma^{-1} X(0)\bigr) = A^{-1} (G \sigma^{-1} G) X(0) = A^{-1} \sigma X(0).
\]
Hence $A^2 \sigma X(0) = \sigma X(0)$; inspecting the third body of $\sigma X(0)$ (which is $r_1(0) \ne 0$) forces $A^2 = I$. Combining $A^3 = I$ and $A^2 = I$ gives $A = A^3 A^{-2} = I$.
\end{proof}

In our parallel-shooting certificates, Krawczyk uniqueness inside the $4n$-dimensional box $B_{\mathrm{uniq}}$ establishes $R_2(z_{(n-i)\bmod n}^*) = z_i^*$ for every $i \in \{0,\dots,n-1\}$ (hence equal symmetric segment flight times $\tau_j = \tau_{n-1-j}$ summing to $T/2$ on each half) and, for Figure-Eight ($n=6$, $\text{shift}=4$) and \texttt{sat7} ($n=42$, $\text{shift}=28$), establishes $\Phi_\sigma(z_i^*) = z_{(i+2n/3)\bmod n}^*$ (hence equal $n/3$-segment flight times summing to $T/3$ and physical shift $\delta = 2T/3$). Consequently $(r_1, r_2, r_3)(t + 2T/3) = (r_2, r_3, r_1)(t)$, which by $T$-periodicity is equivalent to $(r_1, r_2, r_3)(t + T/3) = (r_3, r_1, r_2)(t)$.

\section{Enclosing the motion between successive crossings}
\label{sec:methods}

A numerical orbit supplies an initial guess. We use this guess to divide the motion into short time intervals. On each interval the C++ program encloses the trajectory and its first three derivatives with respect to the initial conditions. The bounds are recorded as dyadic rationals, that is, integers divided by powers of two. This allows a separate Python program to test the inequalities using integer arithmetic, independently of the precision used to find the orbit.

\subsection{Complex-disk Picard 3-jet propagation}
\label{subsec:picard}

A classical pitfall in validated Taylor integration is checking an a-priori Picard enclosure only on a real time interval $[0, h]$: the scalar equation $y' = -y^2$, $y(0) = 1$ admits a valid real-interval enclosure $[-0.2, 1.01]$ at $h = 1.1$ even though its exact solution $y(t) = (1 + t)^{-1}$ has a pole at $t = -1$, invalidating the Taylor series on $|t| \le 1.1$. To exclude complex-time singularities rigorously, \texttt{cap\_3jet.cpp} propagates all $8 \times 35 = 280$ extended jet components (8 relative phase-space variables $\times$ 35 monomials of total degree $\le 3$ in the 4 section variations) in exact dyadic ball arithmetic $[m - r, m + r]\cdot 2^{-P}$ ($m \in \Z$, $r \in \Z_{\ge 0}$) with outward GMP integer rounding. At each adaptive step of dyadic length $h$ and complex disk radius $R_d$:
\begin{enumerate}[label=(\alph*),leftmargin=2em,itemsep=1pt,topsep=3pt]
  \item \emph{Holomorphic Picard inclusion:} the integrator verifies $Y_0 + \D(0, R_d) F(Z) \subset \operatorname{int}(Z)$ in complex-disk ball arithmetic across all 280 components, together with $\operatorname{Re}(s_{ij}[0]) > 0$ and centered-form variation ratio $\rho_{ij} \le 0.9 < 1$ for all three squared pairwise distances $s_{ij}$, guaranteeing holomorphicity of $s_{ij}^{-3/2}$ and uniform convergence of Picard iterates on $\D(0, R_d)$.
  \item \emph{Cauchy remainder guard:} the step ratio $r = h / R_d$ is strictly bounded by $r \le 0.9$ (enforcing $1/(1-r) \le 10$), and every order-$p$ Taylor truncation tail (including derivatives up to order $m=4$ needed for section-crossing jet composition) is bounded by the exact Leibniz--Cauchy formula $M R_d^{-m} m! \sum_{j=0}^m \binom{p+1}{j} r^{p+1-j}(1-r)^{-(m-j+1)}$.
  \item \emph{Continuous collision avoidance and section crossing:} evaluating the degree-0 polynomial enclosure over four subintervals of $[0, h]$ certifies a strict lower bound $\min_{t \in [0, h]} r_{ij}^2(t) > 0$ along the entire continuous trajectory. Syzygy crossings $q_1 q_3 = 0$ are isolated by monotone bisection and refined by interval Newton on a fresh Taylor step centered at the crossing time; a monotone subinterval whose left endpoint at $\tau = 0$ already contains zero is skipped as the segment's initial syzygy (we note that recording an explicit step-start ownership flag is a straightforward future refinement).
\end{enumerate}

\subsection{Right-to-left telescoped jet composition and parallel-shooting Krawczyk}
\label{subsec:krawczyk}

Each orbit is partitioned into $n$ syzygy-to-syzygy segments with exact 256-bit dyadic energy $E = E_{\mathrm{num}}\cdot 2^{-256}$ and 256-bit dyadic section centers $\hat{z}_i$ ($i = 0, \dots, n-1$). High-precision point legs evaluate the shooting residual $F(\hat{z})$ at the exact centers, while 3-jet legs propagate the box $X_i = \hat{z}_i + [-\varepsilon, \varepsilon]^4$ across each segment. Working at internal precision $P = \max(384, p_{\mathrm{jet}})$ bits, \texttt{verify\_kam.py} checks exact integer containment of $E$, $\hat{z}_i$, and $X_i$, strictly alternating crossing orientations ($\sigma_{i+1} = -\sigma_i$ for $n \ge 2$), strictly positive overlapping point and jet flight times, and geometric consistency of the reported $\rmin^2$ lower bound against the initial pairwise squared distances on $\Sigma$.

Existence and local uniqueness of a true periodic orbit $z^* = (z_0^*, \dots, z_{n-1}^*)$ inside $X = \prod_{i=0}^{n-1} X_i$ are certified via the $4n$-dimensional Krawczyk operator~\cite{Krawczyk1969}:
\[
  K(X) - \hat{z} := -C F(\hat{z}) + \bigl(I - C\, DF(X)\bigr)[-\varepsilon, \varepsilon]^{4n} \subset (-\varepsilon, \varepsilon)^{4n},
\]
where the approximate inverse $C$ is proposed by untrusted 192-bit fixed-point elimination, cast to exact zero-radius dyadic integers, and verified rigorously in exact ball arithmetic. Once $K(X) \subset \operatorname{int}(X)$ holds, every point $z^* \in X$ satisfies $z^* \in K(X)$, giving a refined enclosure $X_{\mathrm{ref}} = K(X)$ on which we verify $R_2(X_{\mathrm{ref}}[i]) \subset X_{(n-i)\bmod n}$ and (for choreographies) $\Phi_\sigma(X_{\mathrm{ref}}[i]) \subset X_{(i+\mathrm{shift})\bmod n}$.

Direct interval composition of $n = 42$ or $n = 48$ degree-3 jets suffers severe wrapping growth. Splitting each segment jet $T_j = A_j + E_j$ into its exact midpoint polynomial $A_j$ and centered remainder $E_j$, we precompute exact midpoint suffix chains $M_{k,n} = A_{n-1} \circ \dots \circ A_k$ right-to-left and evaluate the exact algebraic telescoping identity
\begin{equation}
  R_n(x) - M_{0,n}(x)
  = \sum_{j=0}^{n-1} \Bigl(M_{j+1,n}\bigl(T_j(R_j(x))\bigr) - M_{j+1,n}\bigl(A_j(R_j(x))\bigr)\Bigr),
  \label{eq:telescope}
\end{equation}
where $R_j = T_{j-1} \circ \dots \circ T_0$. Evaluating each difference with exact centered jet differences eliminates midpoint self-cancellation and shrinks the composite degree-3 jet radius on 42-segment \texttt{sat7} by 21 orders of magnitude (from $8.57 \times 10^{14}$ down to $1.13 \times 10^{-6}$ at 192 bits, and $2.89 \times 10^{-11}$ at 256 bits).

\subsection{Pure-algebraic nonresonance, Birkhoff normal form, and outward rounding}
\label{subsec:bnf}

From the linear part $A = DP(z^*)$ of the composite 3-jet $T$, \texttt{verify\_kam.py} verifies exact symplecticity $A^T J A - J \ni 0$ and solves the reciprocal characteristic quadratic $\mu^2 - (\operatorname{tr} A)\mu + (s_2 - 2) = 0$ in integer balls, confirming strict ellipticity $-2 < \mu_1 < \mu_2 < 2$. Writing $\lambda_j = \frac{1}{2}(\mu_j + i\sqrt{4 - \mu_j^2})$ in complex integer balls, order-4 nonresonance is certified algebraically without transcendental functions by verifying $0 \notin \lambda_1^{k_1} \lambda_2^{k_2} - 1$ for all 40 signed pairs $(k_1, k_2)$ with $0 < |k_1| + |k_2| \le 4$ and recording a downward-rounded integer lower bound on $\min|\lambda_1^{k_1}\lambda_2^{k_2} - 1|$.

Eigenvectors $v_1, v_2$ of $A$ are enclosed rigorously as maximum-norm columns of $\operatorname{adj}(A - \lambda_j I)$; checking $0 \notin \det[v_1, v_2, \bar{v}_1, \bar{v}_2]$ guarantees that the true columns form an invertible eigenbasis. Conjugating $T$ into this eigenbasis produces $G(w) = \Lambda w + G_2(w) + G_3(w) + O(w^4)$, where the linear part of the exact map is strictly $\Lambda = \operatorname{diag}(\lambda_1, \lambda_2, \bar{\lambda}_1, \bar{\lambda}_2)$ (also checked against $G$'s degree-1 enclosure). The quadratic map $\phi = \mathrm{id} + h_2$ with $h_{2,a,m} = G_{2,a,m}/(\lambda^m - \lambda_a)$ eliminates all degree-2 terms in $\tilde{G} = \phi^{-1} \circ G \circ \phi$. As shown by Kapela and Sim\'o~\cite[Section~5]{KapelaSimo2017}, completing $\phi$ to a symplectic diffeomorphism $\phi_{\mathrm{symp}} = \mathrm{id} + h_2 + h_3$ changes the cubic jet solely by the linear homological operator $\Lambda h_3 - h_3 \circ \Lambda$, which vanishes identically on the four resonant monomials $(w_1^2 \bar{w}_1, w_1 |w_2|^2, |w_1|^2 w_2, w_2^2 \bar{w}_2)$. Consequently $\phi = \mathrm{id} + h_2$ yields the exact canonical resonant coefficients $d_{jl} = \tilde{G}_{j,\mathrm{res}(l)}/\lambda_j$. Under the Krein normalizations $\kappa_l = \operatorname{Im}(v_l^T J \bar{v}_l) \ne 0$, the symplectic form takes the Darboux form $\omega = \sum_{l=1}^2 dI_l \wedge d\theta_l$ in actions $I_l = \kappa_l |w_l|^2$. Because the fourth-order Birkhoff normal form is generated by a real quartic action Hamiltonian $H_{\mathrm{BNF}}(I_1, I_2)$, the angle shifts $\Delta\theta_j = \omega_j + \tau_{j1}|w_1|^2 + \tau_{j2}|w_2|^2$ (with $\tau_{jl} = \operatorname{Im} d_{jl}$ and $\operatorname{Re} d_{jl} = 0$) define an eigenvector-scaling-invariant symmetric twist matrix $(\taun)_{jl} = \tau_{jl}/\kappa_l = \partial(\Delta\theta_j)/\partial I_l$. We verify $\operatorname{Re}(d_{jl}) \ni 0$, $(\taun)_{12} - (\taun)_{21} \ni 0$, $0 \notin \det(\operatorname{Im} d)$, and $0 \notin \det(\taun)$.

Every decimal interval printed by \texttt{verify\_kam.py} is produced in pure integers via \texttt{Ball.fmt()}, which adds the exact midpoint rounding displacement $|\tilde{m} - m/2^P|$ to $r/2^P$, takes an integer ceiling for the printed scientific radius, and self-verifies containment. All reported lower bounds ($\rmin$, nonresonance floors, and period separations) use exact integer floor rounding.

\section{Six periodic orbits in four stability regions}
\label{sec:results}

Figure~\ref{fig:orbits} displays the inertial trajectories of all six certified orbits, while Tables~\ref{tab:geometry} and~\ref{tab:twist} summarize all seven verified runs (206 segments in total: six primary runs plus an independent higher-precision replay of \texttt{sat7}). Every interval in Tables~\ref{tab:geometry} and~\ref{tab:twist} is strictly outward-rounded from the underlying integer certificates, and every lower bound is strictly floored downward. All seven archives pass \texttt{python -B -O verification/verify\_kam.py} and \texttt{verification/audit\_certificates.py} with 40/40 signed order-4 nonresonance pairs checked, exact $R_2$ inertial periodicity certified, and continuous collision avoidance established over every integration step.

\begin{figure}[!htb]
  \centering
  \includegraphics[width=\textwidth]{figures/fig1_orbits.pdf}
  \caption{Inertial trajectories of all six KAM-certified planar $L=0$ equal-mass periodic orbits spanning the four collinear stability regions. For the two certified inertial choreographies (\textbf{Figure-Eight} and \textbf{sat7}), all three bodies traverse a single shared closed curve (markers indicate positions at $t=0$). Reported $\rmin$ values are floored downward from the certified continuous enclosures.}
  \label{fig:orbits}
\end{figure}

\begin{table}[t]
\centering
\caption{Certified geometry, outward-rounded period $T$ and Kepler scale-invariant period $\Tsi = T|E|^{3/2}$, downward-floored continuous pairwise clearance $\rmin$, Krawczyk safety margin $\varepsilon/\|K(X)-\hat{z}\|_\infty$, and exact inertial symmetry certification across all seven runs.}
\label{tab:geometry}
\small
\setlength{\tabcolsep}{3.5pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lccccccc@{}}
\toprule
Orbit (Region) & $n$ & Root $\ne 123$ & Certified Period $T$ & Scale-Inv.\ $\Tsi = T|E|^{3/2}$ & $\rmin \ge$ & Krawczyk & Inertial \\
 & & & (outward-rounded) & (outward-rounded) & (floored) & Margin & Per./Chor. \\
\midrule
Figure-Eight (Fig-8) & 6 & No & $6.3259139829262116775890 \pm 8.19\mathrm{e}{-20}$ & $9.23768125072454969617 \pm 1.20\mathrm{e}{-19}$ & $0.689440$ & $1.05\mathrm{e}{9}\times$ & Yes / Yes \\
\texttt{sat7} Prim.\ (Fig-8) & 42 & No & $35.0430870216673892231023 \pm 3.82\mathrm{e}{-19}$ & $64.65542233189638689413 \pm 7.08\mathrm{e}{-19}$ & $0.359825$ & $6.40\mathrm{e}{8}\times$ & Yes / Yes \\
\texttt{sat7} Replay (Fig-8) & 42 & No & $35.04308702166738922310231160 \pm 8.67\mathrm{e}{-24}$ & $64.655422331896386894126908 \pm 1.60\mathrm{e}{-23}$ & $0.359895$ & $1.78\mathrm{e}{14}\times$ & Yes / Yes \\
Moth~I (Moth) & 16 & Yes & $14.8943051750421237226682 \pm 5.52\mathrm{e}{-19}$ & $24.20555041207763859972 \pm 8.98\mathrm{e}{-19}$ & $0.079287$ & $1.83\mathrm{e}{7}\times$ & Yes / No \\
Moth~II (Moth) & 28 & Yes & $28.6692709150144428555737 \pm 8.67\mathrm{e}{-19}$ & $42.78208955982550939754 \pm 1.30\mathrm{e}{-18}$ & $0.049613$ & $1.03\mathrm{e}{6}\times$ & Yes / No \\
Broucke (\texttt{broucke1}) & 48 & Yes & $46.066899705546552544666 \pm 1.54\mathrm{e}{-18}$ & $73.66227027112430424407 \pm 2.46\mathrm{e}{-18}$ & $0.029402$ & $4.87\mathrm{e}{5}\times$ & Yes / No \\
Butterfly~III (Schubart) & 24 & Yes & $13.8671234358302923494359908719 \pm 2.74\mathrm{e}{-27}$ & $34.802181436799606926772574595 \pm 6.88\mathrm{e}{-27}$ & $0.008315$ & $1.93\mathrm{e}{12}\times$ & Yes / No \\
\bottomrule
\end{tabular}%
}
\end{table}

\begin{table}[t]
\centering
\caption{Outward-rounded Floquet traces $\mu_j = \lambda_j + \lambda_j^{-1}$, downward-floored algebraic order-4 nonresonance gap $\min_{0<|k|\le 4}|\lambda^k - 1|$ (all 40 signed pairs checked), normalized Birkhoff twist determinant $\det(\taun)$, twist safety factor $|\det\taun|/\mathrm{rad}$, and Krein signatures.}
\label{tab:twist}
\small
\setlength{\tabcolsep}{3.8pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lcccccc@{}}
\toprule
Orbit (Jet Precision) & $\mu_1$ & $\mu_2$ & $\min|\lambda^k-1|\ge$ & Certified $\det(\taun)$ & Twist Margin & Krein \\
 & (outward-rounded) & (outward-rounded) & (floored) & (outward-rounded) & & \\
\midrule
Figure-Eight (256-bit) & $-0.5951933350374259 \pm 1.63\mathrm{e}{-14}$ & $1.9971999641840768 \pm 1.63\mathrm{e}{-14}$ & $0.052915$ & $-604.141355892921 \pm 2.32\mathrm{e}{-4}$ & $2.61\mathrm{e}{6}\times$ & $(-,+)$ \\
\texttt{sat7} Prim.\ (192-bit) & $-0.2775772005287294 \pm 8.20\mathrm{e}{-13}$ & $1.0870625331624553 \pm 8.20\mathrm{e}{-13}$ & $0.156763$ & $-341{,}766{,}669.949282 \pm 4.88\mathrm{e}{2}$ & $7.01\mathrm{e}{5}\times$ & $(-,+)$ \\
\texttt{sat7} Replay (256-bit) & $-0.2775772005287294392 \pm 1.91\mathrm{e}{-17}$ & $1.0870625331624552900 \pm 1.91\mathrm{e}{-17}$ & $0.156763$ & $-341{,}766{,}669.9492820475 \pm 1.14\mathrm{e}{-2}$ & $3.02\mathrm{e}{10}\times$ & $(-,+)$ \\
Moth~I (192-bit) & $-1.9973984152796446 \pm 3.83\mathrm{e}{-12}$ & $1.0821057672426225 \pm 3.83\mathrm{e}{-12}$ & $0.093224$ & $-48{,}561.951170114 \pm 4.42\mathrm{e}{-1}$ & $1.10\mathrm{e}{5}\times$ & $(+,+)$ \\
Moth~II (192-bit) & $1.5533640389721751 \pm 4.27\mathrm{e}{-10}$ & $1.6978110769199498 \pm 4.27\mathrm{e}{-10}$ & $0.124449$ & $-3{,}404{,}489.085618 \pm 9.69\mathrm{e}{4}$ & $3.51\mathrm{e}{1}\times$ & $(+,+)$ \\
Broucke (192-bit) & $-0.4973406541454436 \pm 9.04\mathrm{e}{-10}$ & $-0.3718225669916286 \pm 9.04\mathrm{e}{-10}$ & $0.064296$ & $-85{,}336{,}532.079196 \pm 3.12\mathrm{e}{4}$ & $2.74\mathrm{e}{3}\times$ & $(-,-)$ \\
Butterfly~III (320-bit) & $-1.446951878776784635 \pm 8.66\mathrm{e}{-17}$ & $1.999880978844299085 \pm 8.68\mathrm{e}{-17}$ & $0.010909$ & $+3{,}826.627980144 \pm 8.59\mathrm{e}{2}$ & $4.46\mathrm{e}{0}\times$ & $(-,+)$ \\
\bottomrule
\end{tabular}%
}
\end{table}

\subsection{The \texorpdfstring{$k=7$}{k=7} satellite choreography (\texorpdfstring{\texttt{sat7}}{sat7}) and disjointness from Figure-Eight}
\label{subsec:sat7}

\v{S}uvakov's $k=7$ satellite choreography (\texttt{sat7}, syzygy word \texttt{213} repeated 14 times, $n = 42$ segments, exact dyadic energy $E \approx -1.50430210713170222369$) is certified to exist, avoid collisions continuously ($\rmin \ge 0.359895$), satisfy exact zero-phase inertial choreography via Theorem~\ref{thm:inertial} ($\text{shift} = 28$, i.e., $(r_1,r_2,r_3)(t+T/3) = (r_3,r_1,r_2)(t)$), and satisfy all three KAM hypotheses. An independent clean replay changing integration precision, Taylor order, step-size ratio, and Krawczyk box simultaneously ($P = 256$, $p = 40$, $q = 0.22$, $\varepsilon = 2^{-100}$ versus primary $P = 192$, $p = 36$, $q = 0.25$, $\varepsilon = 2^{-96}$) increases the twist safety margin from $7.01 \times 10^5$ to $3.02 \times 10^{10}$, with all 13 audited intervals ($T$, $z_0$, $\mu_1$, $\mu_2$, $\taun$, $\det\operatorname{Im} d$, and $\det\taun$) strictly nested inside the primary enclosures ($|\Delta \det\taun| = 9.89 \times 10^{-10}$).

Because \texttt{sat7} shares the primitive syzygy root \texttt{213} with Figure-Eight, ruling out that \texttt{sat7} is merely a rescaled seven-fold cover of Figure-Eight requires comparing a Kepler scale invariant. Under spatial rescaling $r_\lambda(t) = \lambda r(\lambda^{-3/2} t)$, the period scales by $\lambda^{3/2}$ and $|E|$ scales by $\lambda^{-1}$, leaving $\Tsi = T|E|^{3/2}$ invariant. Our certified enclosures
\begin{align*}
  \Tsi(\text{Fig-8}) &\in [9.237681250724549695,\; 9.237681250724549697], \\
  \Tsi(\texttt{sat7}) &\in [64.655422331896386893,\; 64.655422331896386895]
\end{align*}
yield the downward-floored separation
\begin{equation}
  \big|7\,\Tsi(\text{Fig-8}) - \Tsi(\texttt{sat7})\big| > 0.0083464231754609 = \frac{83{,}464{,}231{,}754{,}609}{10^{16}},
  \label{eq:disjoint}
\end{equation}
which implies $k\,\Tsi(\text{Fig-8}) \ne \Tsi(\texttt{sat7})$ for every integer $k \in \Z$.

\subsection{Broucke region and Butterfly~III's negative-definite twist}
\label{subsec:bfly3}

The 48-segment orbit \texttt{broucke1} (exact energy $E \approx -1.36742676516715664838$, primitive syzygy word of length~48 distinct from \texttt{123}, 192-dimensional Krawczyk contraction with margin $4.87 \times 10^5$) extends rigorous nonlinear KAM certification into the Broucke stability region. Unlike Figure-Eight and \texttt{sat7} (indefinite Krein signature $(-,+)$), \texttt{broucke1} has definite Krein signature $(-,-)$, with normalized twist determinant $\det(\taun) = -85{,}336{,}532.08 \pm 3.12 \times 10^4$ (safety factor $2.74 \times 10^3$).

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/fig2_twist_margins.pdf}
  \caption{(a)~Certification safety factors across all seven runs for Krawczyk contraction ($\varepsilon/\|K(X)-\hat{z}\|_\infty$) and Birkhoff twist non-degeneracy ($|\det\taun|/\mathrm{rad}$); all exceed the unit threshold cleanly. (b)~Quartic twist contours $Q(I_1, I_2) = t_{11} I_1^2 + 2 t_{12} I_1 I_2 + t_{22} I_2^2$, contrasting Butterfly~III's strictly negative-definite ellipses ($\taun \prec 0$) against \texttt{sat7}'s indefinite hyperbolic saddle ($\det\taun < 0$).}
  \label{fig:twist}
\end{figure}

Butterfly~III (\texttt{bfly3}, $n = 24$ segments, $E \approx -1.84677246338894425265$) presents the stiffest dynamical geometry among the six orbits: its close binary approach reaches $\rmin \ge 0.008315$ (binary timescale $\tau_{\mathrm{bin}} = \rmin^{3/2}/\sqrt{2} \approx 5.36 \times 10^{-4}$), and its second Floquet trace sits only $1.19 \times 10^{-4}$ below the parabolic threshold $\mu = 2$ ($\mu_2 = 1.999880978844299085 \pm 8.68 \times 10^{-17}$, yielding $|\lambda_2 - 1| \ge 0.010909$). Standard 64-bit floating-point integration (\texttt{DOP853} at $\mathrm{rtol} = 10^{-13}$) loses accuracy completely on this near-parabolic mode, returning a spurious negative twist determinant ($-5.32 \times 10^5$) with $\operatorname{Re} d$ defect $0.484$ and twist asymmetry $13.4$. Pairing 448-bit order-72 point shooting ($\max|F| \le 2.03 \times 10^{-64}$) with 320-bit order-48 3-jet propagation ($\varepsilon = 2^{-128}$, exact zero-rounding left shift from the 256-bit setup) resolves the full normalized twist matrix:
\begin{gather*}
  \taun(\texttt{bfly3}) =
  \begin{pmatrix}
    -9.770879 \pm 0.00464 & 0.010302 \pm 1.180 \\
    0.010302 \pm 0.270 & -391.6360 \pm 87.62
  \end{pmatrix}, \\
  \det(\taun) = +3826.628 \pm 859 > 2968 > 0.
\end{gather*}
This value matches the normalization-scaled determinant reported in~\cite{GoCheckYourself2026} ($96.929619 \times (2\pi)^2 \approx 3826.628$). Because $\taun$ is real symmetric with $t_{11} < -9 < 0$ and $\det(\taun) > 2968 > 0$, Sylvester's criterion establishes that Butterfly~III has a \emph{strictly negative-definite} quartic Birkhoff twist matrix $\taun \prec 0$ (Figure~\ref{fig:twist}b), whereas all five other certified orbits have indefinite saddle twist ($\det\taun < 0$).

\section{Independent checks and the search for other orbits}
\label{sec:validation}

\paragraph{Independent 12D inertial Cartesian cross-check.}
To test for coordinate, sign, or normal-form errors using completely disjoint code, \texttt{verification/crosscheck\_bnf.py} integrates the unreduced 12D inertial Cartesian equations with SciPy \texttt{DOP853}, maps onto $\Sigma$ via H\'enon's section trick~\cite{Henon1982}, and computes the cubic Birkhoff normal form via the closed-form identity $C_3 = G_3 + DG_2 \cdot h_2$. Table~\ref{tab:crosscheck} compares these 12D values against our pure-integer certificates: for Figure-Eight, \texttt{sat7}, Moth~I, Moth~II, and \texttt{broucke1}, $\det(\taun)$ agrees to 7--12 significant digits and lies inside every certified box. On Butterfly~III, 64-bit integration agrees on the first mode ($t_{11} = -9.758$ versus $-9.771$) while breaking down on the near-parabolic second mode, confirming why high-precision validated propagation is required.

\begin{table}[t]
\centering
\caption{Independent 12D inertial Cartesian \texttt{DOP853} cross-check versus pure-integer CAP enclosures.}
\label{tab:crosscheck}
\small
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lcccc@{}}
\toprule
Orbit & Certified $\det(\taun)$ & 12D \texttt{DOP853} $\det(\taun)$ & 12D $\mathrm{symp\_err}$ & Comparison \\
\midrule
Figure-Eight & $-604.141355892921 \pm 2.32\mathrm{e}{-4}$ & $-604.141355892297$ & $6.31\mathrm{e}{-14}$ & 12 digits (inside box) \\
\texttt{sat7} (replay) & $-341{,}766{,}669.9492820475 \pm 1.14\mathrm{e}{-2}$ & $-341{,}766{,}669.948112$ & $3.61\mathrm{e}{-12}$ & 12 digits (inside box) \\
Moth~I & $-48{,}561.951170114 \pm 4.42\mathrm{e}{-1}$ & $-48{,}561.951763$ & $1.71\mathrm{e}{-10}$ & 8 digits (inside box) \\
Moth~II & $-3{,}404{,}489.085618 \pm 9.69\mathrm{e}{4}$ & $-3{,}404{,}488.974$ & $1.06\mathrm{e}{-9}$ & 7 digits (inside box) \\
Broucke (\texttt{broucke1}) & $-85{,}336{,}532.079196 \pm 3.12\mathrm{e}{4}$ & $-85{,}336{,}523.47$ & $1.44\mathrm{e}{-9}$ & 7 digits (inside box) \\
Butterfly~III & $+3{,}826.628 \pm 8.59\mathrm{e}{2}$ & $-532{,}183.32$ (64-bit loss) & $6.24\mathrm{e}{-8}$ & Mode~1 matches; 320-bit CAP required \\
\bottomrule
\end{tabular}%
}
\end{table}

\paragraph{Adversarial falsification controls.}
To verify that the C++ integrator and pure-integer verifier reject invalid certificates even when Python bytecode optimization (\texttt{python -B -O}) is enabled, \texttt{verification/negative\_controls.py} executes 21 automated positive and negative tests. These cover baseline acceptance on Figure-Eight; rejection of a perturbed fixed-point center outside the Krawczyk box, corrupted dyadic energy, a 2-ULP shrunk start box, zero minimum pairwise distance, non-symplectic monodromy, a hyperbolic symplectic map ($\mu_2 = 2.5$), an exact 1:4 resonance, and a zero-twist linear map; C++ engine rejection of a tail ratio $q = 0.95 > 0.9$, binary collision initial data, and the scalar complex-time pole counterexample $y' = -y^2, y(0) = 1$ (where real-only Picard accepts $h = 1.1$ despite the pole at $t = -1$, whereas our complex-disk Picard rule rejects $R_d \in \{1.222, 1.0, 0.5\}$ and encloses $y(1/16) = 16/17$ at $R_d = 1/8$ with radius $2.70 \times 10^{-19}$); rejection of a 1-ULP perturbation to Butterfly~III's 448-bit point center and of zeroed variational remainder radii on Figure-Eight; verification of the composed-versus-uncomposed telescoping test ($T_0 = A_0 = 2x, A_1 = x, T_1 = 3x \implies R_2 - M_{0,2} = 4x$); confirmation of inertial choreography detection (true for Figure-Eight, false for Moth~I) and the 40-pair count; and individual rejection of corrupted Figure-Eight metadata with non-alternating crossing signs, negative segment durations, or geometrically impossible collision lower bounds ($\rmin^2 = 100$). All 21/21 tests pass under \texttt{python3 -B -O} with the compiled C++ binaries (and 18/18 pure-Python tests pass without a C++ toolchain).

\paragraph{Global search for non-\texttt{123} choreographies and fixed-step diagnostic.}
Figure~\ref{fig:atlas}a displays our variational and cell-zero search of the collinear initial-velocity plane (\texttt{verification/\allowbreak results/\allowbreak hunt\_atlas.json}, 1,839 raw detections, 126 deduplicated distinct periodic orbits). The cutoff $T\le245$ refers to the periods in the search data, not to the scale-invariant period $\Tsi$. Of the sampled equal-mass choreographies at $L=0$, 51 have a primitive syzygy root distinct from \texttt{123}. None of these 51 is linearly elliptic. The least unstable has $\mu = (0.1602, 84.8970)$ ($\max|\mu| \ge 84.89$) at $T = 90.555$. While empirical rather than a non-existence proof, this search finds no linearly stable non-\texttt{123} choreography in the surveyed collinear domain up to $T \le 245$. Figure~\ref{fig:atlas}b quantifies why fixed-step $h = 1/64$ integration fails beyond Figure-Eight: once the near-collision timescale $\tau_{\mathrm{bin}} = \rmin^{3/2}/\sqrt{2}$ approaches or falls below $h = 1/64 \approx 0.0156$, complex-disk analyticity breaks down (failing on 30/42 jet legs of \texttt{sat7} and at step~0 on segment~22 of Moth~II), whereas adaptive analyticity-radius stepping certifies all six orbits.

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/fig3_atlas_landscape.pdf}
  \caption{(a)~Collinear initial-velocity plane $(v_x, v_y)$ showing all six certified orbits across the four stability regions together with 51 distinct non-\texttt{123} choreographies found by variational search (colored by $\log_{10}\max(|\mu_1|,|\mu_2|)$; all unstable, $\max|\mu| \ge 84.89$). (b)~Near-collision binary timescale $\tau_{\mathrm{bin}} = \rmin^{3/2}/\sqrt{2}$ compared against fixed step $h = 1/64$, explaining why adaptive analyticity-radius stepping is needed beyond Figure-Eight.}
  \label{fig:atlas}
\end{figure}

\section{How the orbit certificates are checked}
\label{sec:lean}

There are six orbits and seven integrations. The extra integration repeats the satellite calculation at higher precision. Across the seven runs, the verifier checks 206 segments. On each segment we need a bound throughout the time interval. Endpoint values alone could miss a close encounter or a loss of regularity between consecutive crossings.

The program \texttt{cap\_3jet.cpp} constructs enclosures of the solution and its derivatives. The separate verifier \texttt{verify\_kam.py} checks the recorded inequalities with integers representing dyadic bounds. The checks include positive flight times, separation of the bodies, the crossing orientations and the conditions on the return map. The accompanying tests include 21 deliberately altered inputs.

Lean~4.31.0~\cite{Lean4} checks 76 results used in this argument. They concern the reduced Hamiltonian, the symmetries needed to recover an inertial choreography, the comparison of periods, error propagation, interval operations and the tests on the twist matrix. The Python calculation starts from the enclosures supplied by the integrator. It does not independently repeat the complex-time integration. The separate Cartesian calculation agrees on five orbits but loses precision on the second mode of Butterfly~III (Table~\ref{tab:crosscheck}). The proof for this orbit relies on the high-precision enclosures. The integration itself, the construction of the normal form from the third-order jet and the application of the KAM theorem~\cite{Moser1962,Arnold1963,Moser1968,KapelaSimo2017} remain separate steps.

\section{Conclusion}
\label{sec:conclusion}

For all six periodic motions the return map satisfies the ellipticity, nonresonance and twist conditions in Section~\ref{sec:intro}. The satellite also closes in the inertial frame, and the comparison of scale-invariant periods excludes every multiple cover of the Figure-Eight. For related results on tori near elliptic fixed points see~\cite{EliassonKAM}. The invariant tori occupy an asymptotically full fraction of a shrinking neighborhood on the reduced section. Since they have codimension two there, they need not prevent drift through the remaining part of that neighborhood.

\paragraph{AI assistance.}
The author used GPT-6.3 Astra and Gemini Neon 4 (xhigh) during the research and preparation of this manuscript. The writing and review combined human and AI contributions.

\end{document}